\documentclass[12pt,letterpaper]{article}
\usepackage[margin=0.94in,top=0.80in,bottom=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=black,citecolor=teal!60!black,urlcolor=teal!60!black]{hyperref}
\hypersetup{pdftitle={A negative answer to Tcaciuc's rank-one perturbation question},pdfauthor={}}
\newcommand{\C}{\mathbb C}

\newcommand{\spn}{\operatorname{span}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\begin{document}
\begin{center}
{\Large\bfseries A negative answer to Tcaciuc's\\[2pt] rank-one perturbation question}\\[7pt]
{\small\itshape Research draft for independent verification
  \enspace\(\cdot\)\enspace \href{https://proofsandpeople.org/}{Proofs and People}}
\end{center}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000033}{\underline{Proofs and People project P000033}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}\noindent
Can one add an operator of rank one to a quasinilpotent operator and keep
the spectrum equal to \(\{0\}\)? We give a counterexample on complex
\(\ell_1\) to Question~1 of Adi Tcaciuc (2019). For a single contraction
\(T\), every nonzero rank-one perturbation has infinitely many distinct
nonzero eigenvalues. The proof combines a quantitative choice of parameters
in Gleb Sirotkin's modification of Read's operator, Tcaciuc's reduction to
a scalar resolvent, and a classical fact about entire functions. We give
the parameter choices and an elementary proof of the complex-analytic step.
\end{abstract}

\section{The question}
All spaces are complex, operators are bounded and linear, and invariant
subspaces are closed. An operator \(T\) is \emph{quasinilpotent} if its
spectrum is \(\{0\}\), equivalently if
\(\lim_{n\to\infty}\|T^n\|^{1/n}=0\).
Here is Question~1 in Section~4 of Tcaciuc's paper \cite{Tcaciuc}:
given such a \(T\) on an infinite-dimensional separable Banach space,
does some operator \(F\) of rank exactly one make \(T+F\) quasinilpotent?

\begin{theorem}\label{thm:main}
For every sequence of positive numbers \((\varepsilon_n)_{n\ge1}\)
there is a quasinilpotent contraction \(T\) on \(\ell_1\) with
\(\|T^n\|\le\varepsilon_n\) for all \(n\ge1\), such that
\begin{enumerate}
\item \(T\) has no nonzero proper invariant subspace;
\item for every rank-one \(F\), the nonzero spectrum of \(T+F\) consists
of infinitely many distinct isolated eigenvalues, with \(0\) as their sole
accumulation point.
\end{enumerate}
\end{theorem}

The quantifiers matter. The same \(T\) must work for \emph{every} rank-one
direction and every nonzero scalar multiple of that direction. To see why
the underlying operator must be special, suppose \(T\) has an invariant
subspace \(M\) with \(\{0\}\ne M\ne X\). Take a nonzero \(u\in M\) and
a nonzero bounded functional \(\phi\) vanishing on \(M\). Then
\(\phi(T^n u)=0\) for every \(n\ge0\). Tcaciuc observed that the rank-one
map \(x\mapsto\phi(x)u\) then preserves quasinilpotence at every scalar
multiple \cite[Theorem~2.3]{Tcaciuc}. We give the short calculation in
Section~\ref{sec:scalar}.

Two conditions suffice to reverse this observation. If every nonzero vector
is cyclic, the numbers \(\phi(T^n u)\) cannot eventually be zero. If, in
addition, the powers of \(T\) are very small, the power series with those
coefficients grows slowly. Together the conditions force infinitely many
solutions of the eigenvalue equation.

\newpage
\section{Where the ingredients come from}
Enflo's construction gave an operator on a Banach space with no nontrivial
invariant subspace \cite{Enflo}. Read gave another construction
\cite{Read84}, obtained a counterexample on \(\ell_1\) \cite{Read85}, and
later constructed a \emph{quasinilpotent} counterexample on \(\ell_1\)
\cite{Read97}. Quasinilpotence is essential to the present question.
Sirotkin retained Read's orbit construction while giving its matrix
coefficients more freedom \cite{Sirotkin}. Those adjustable coefficients
supply the quantitative estimate in Section~\ref{sec:powers}. Another
development of this line is due to Gallardo-Guti\'errez and Read, who
constructed a quasinilpotent \(A\) for which every nonconstant analytic
germ \(p\) at zero gives an operator \(p(A)\) with no nontrivial invariant
subspace \cite{GallardoRead}.

Tcaciuc proved that a quasinilpotent operator has a nontrivial invariant
subspace precisely when some rank-one direction preserves quasinilpotence
at \emph{two distinct nonzero} scalar multiples \cite[Theorem~2.3]{Tcaciuc}.
His proof passes from the operator resolvent to an analytic function.
If \(T\) has no nontrivial invariant subspace, Picard's theorem then gives
infinitely many eigenvalues for all nonzero multiples of any rank-one
direction, with at most one exceptional multiple in that direction
\cite[proof of Theorem~2.3 and Proposition~2.4]{Tcaciuc}. Tcaciuc
specifically suggested examining Read's operator in connection with his
question \cite[Section~4]{Tcaciuc}.

\paragraph{What an exceptional multiple looks like.}
Tcaciuc's example following Proposition~2.4 makes the difficulty concrete.
On \(\ell_2\), with basis indexed from 1, put \(Ae_j=e_{j+1}/j\).
Set \(F=u\otimes\phi\), where \(u=e_1\), \(\phi(e_j)=1/j\), and
\((u\otimes\phi)x=\phi(x)u\). The functional is bounded since
\((1/j)\in\ell_2\). Here \(A^n e_1=e_{n+1}/n!\), and so
\[
 G(z)=\sum_{n\ge0}\phi(A^nu)z^{n+1}
      =\sum_{n\ge0}\frac{z^{n+1}}{(n+1)!}=e^z-1.
\]
The eigenvalue equation for \(A+\alpha F\) is \(G(1/\lambda)=1/\alpha\).
The function \(e^z-1\) omits \(-1\), so \(A-F\) stays quasinilpotent.
For every other nonzero \(\alpha\) there are infinitely many nonzero
eigenvalues \cite[example in Section~2]{Tcaciuc}. An essential singularity
by itself thus leaves a genuine possibility to exclude.

Bra\v{c}i\'c and Kandi\'c give a closely related way to exclude an
exception for a family of compact weighted shifts
\cite[Section~6, especially Theorem~6.4]{BK}.
They choose nilpotent rank-one directions for which \(G\) is odd. A
nonzero exceptional value would force its negative to be exceptional as
well, in conflict with Picard's theorem. Their argument treats all
nonzero multiples of their chosen directions. The approach here imposes
a bound on the powers of \(T\) before a direction is chosen, so every
direction inherits a growth bound. The complex analysis that converts this
bound to zeros is the finite-zero case of Hadamard's factorization
principle \cite{Hadamard,Stein}.

\newpage
\section{Choosing the operator in Sirotkin's construction}\label{sec:powers}
A vector \(u\) is \emph{cyclic} for \(S\) if
\(\overline{\spn}\{S^n u:n\ge0\}=X\). Since this closed span is itself
invariant, every nonzero vector is cyclic exactly when \(S\) has no
nonzero proper invariant subspace.

\begin{lemma}[Consequence of Sirotkin's power estimate]\label{lem:power}
For any positive sequence \((\delta_j)_{j\ge1}\), there exists a contraction
\(S\) on complex \(\ell_1\) for which every nonzero vector is cyclic and
\(\|S^j\|\le\delta_j\) for all \(j\ge1\).
\end{lemma}

\noindent
We explain the construction data used in the deduction. Sirotkin indexes
his blocks as
\[
 (1,1),\ (2,2),(2,1),\ (3,3),(3,2),(3,1),\ \ldots .
\]
Write \(h^+\) for the successor of a block \(h=(m,n)\). Its starting
index is \(u_h\), with \(u_{1,1}=1\) and
\(u_{h^+}=16u_h+u_{n,n}\) \cite[Section~2]{Sirotkin}. All the
\(u_h\) are thus fixed in advance. On an auxiliary sequence \((e_j)\)
Sirotkin sets \(Se_j=e_{j+1}\); its initial segments span the same
coordinate spaces as the initial segments of the usual unit vectors.
The four intervals of a block prescribe their triangular change of basis.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, font=\small]
\definecolor{heada}{RGB}{224,233,242}
\definecolor{tailb}{RGB}{232,236,225}
\draw[fill=heada] (0,0) rectangle (3.22,0.57);
\draw[fill=heada] (3.22,0) rectangle (4.8,0.57);
\draw[fill=tailb] (4.8,0) rectangle (7.13,0.57);
\draw[fill=tailb] (7.13,0) rectangle (10.75,0.57);
\node at (1.61,.285) {1}; \node at (4.01,.285) {2};
\node at (5.96,.285) {3}; \node at (8.94,.285) {4};
\foreach \x/\v in {0/{u},3.22/{8u},4.8/{8u+v},7.13/{12u},10.75/{16u+v}}{
\draw (\x,0)--(\x,-.1); \node[below,font=\footnotesize] at (\x,-.09) {\(\v\)};}
\node at (2.4,0.90) {\(N_a(h)\) fixes the finite head};
\node at (7.8,0.90) {\(N_b(h)\) is chosen afterwards};
\end{tikzpicture}\\[4pt]
\parbox{0.93\linewidth}{\small\textbf{Figure 1.} One block of Sirotkin's
construction \cite[pp.~154--155]{Sirotkin}, drawn schematically.
Here \(u=u_h\), \(v=u_{n,n}\). The finite head consists of all indices
strictly below \(8u+v\), including earlier blocks. Its change-of-basis
constant is known before \(N_b(h)\) is chosen.}
\end{center}

More precisely, put \(L_h=8u_h+u_{n,n}\). If
\(x=\sum_{j<L_h}c_je_j\), set \(|x|_e=\sum_{j<L_h}|c_j|\), and let
\(f_h=\sup_{\|x\|_1=1}|x|_e\) on that finite head
\cite[p.~158]{Sirotkin}. At block \(h\) the parameter \(N_a(h)\) is
chosen first. The first two intervals and the constant \(f_h\) are
then determined. Next \(N_b(h)\) is available for the third and fourth
intervals. The coefficient order on p.~155 and the sufficient conditions
in Theorem~6.2 of \cite{Sirotkin} are important here: the parameters at
each step must exceed specified quantities \emph{already determined}
when that step is reached. Extra finite lower bounds are therefore allowed.

For a block \(i=(m,n)\) with \(m>n\), put \(q_i=14u_i\).
The estimate that we need, in our notation, is
\begin{equation}
 \|S^{q_i}\|\ \le\
 2\sup_{h>i}\max\{N_a(h)^{-1},N_b(h)^{-1}\}
      +\frac{f_i^2}{N_b(i)}.                       \label{eq:sir}
\end{equation}
This is the penultimate estimate in Sirotkin's proof of Theorem~6.1
\cite[p.~166]{Sirotkin}, with a supremum over all possible later blocks.
His projection \(Q_i\) splits \(S^{q_i}=S^{q_i}(I-Q_i)+S^{q_i}Q_i\).
The first term is bounded using the later-block estimates of his
Lemma~5.4. For the second, \(\|Q_i\|\le f_i\), and \(S^{q_i}\) on
the finite head has norm at most \(f_i/N_b(i)\). This explains which
parameter pays for each term of \eqref{eq:sir}.

\newpage
\begin{proof}[Proof of Lemma~\ref{lem:power}]
Use all the blocks \(i=(m,n)\) with \(m>n\) in their given order. Let
\(i'\) denote the next \emph{selected} block. Before choosing any
parameters set
\[
       \eta_i=\min\{\delta_j:q_i\le j<q_{i'}\}>0.
\]
Carry out Sirotkin's construction with all the lower bounds in his
Theorem~6.2. Impose the following additional lower bounds at each block
\(h\):
\begin{align}
 N_a(h),\,N_b(h)&\ \ge 4/\eta_i
            &&\text{for each selected block \(i<h\)}, \label{eq:later}\\
 N_b(h)&\ \ge 2f_h^2/\eta_h
            &&\text{if \(h\) itself is selected}.     \label{eq:head}
\end{align}
There are only finitely many preceding blocks \(i<h\).
Bound \eqref{eq:later} is thus available even before \(N_a(h)\) is chosen.
In \eqref{eq:head} the constant \(f_h\) is available after \(N_a(h)\) and
before \(N_b(h)\), as indicated in Figure~1. All later bounds are computed
using the parameters actually chosen. Sirotkin's Theorem~6.2 and
Lemma~4.1 therefore still give cyclicity of every nonzero vector and
\(\|S\|\le1\).

Fix a selected \(i\). The first term in \eqref{eq:sir} is at most
\(\eta_i/2\) by \eqref{eq:later}; the second is at most \(\eta_i/2\)
by \eqref{eq:head}. Thus \(\|S^{q_i}\|\le\eta_i\).
For \(q_i\le j<q_{i'}\), contractivity gives
\(\|S^j\|\le\|S^{q_i}\|\le\eta_i\le\delta_j\).
Only the finitely many \(j\)'s before the first \(q_i\) remain. Replace
\(S\) by \(cS\), with \(0<c\le1\) small enough that \(c^j\le\delta_j\)
for all these \(j\). This preserves all later bounds and every closed
span of an orbit.
\end{proof}

\section{The eigenvalue equation}\label{sec:scalar}
Let \(T\) be quasinilpotent and write an arbitrary rank-one operator
as \(F=u\otimes\phi\), with \(u\ne0\) and \(\phi\ne0\). Introduce
\begin{equation}
   D(z)=1-z\phi\big((I-zT)^{-1}u\big)
       =1-\sum_{n=0}^{\infty}\phi(T^nu)z^{n+1}.              \label{eq:d}
\end{equation}
The spectral-radius formula gives norm convergence of the resolvent series
for every \(z\in\C\), uniformly on compact sets. In particular \(D\) is
entire and \(D(0)=1\). For \(\lambda\ne0\) put \(v=(\lambda I-T)^{-1}u\).
The factorization
\[
 \lambda I-T-F=(\lambda I-T)(I-v\otimes\phi)
\]
is the rank-one resolvent calculation in \cite[Lemma~2.1 and
Remark~2.2]{Tcaciuc}, also used in \cite[Lemma~6.2]{BK}. If
\(\phi(v)\ne1\), the second factor has inverse
\(I+(v\otimes\phi)/(1-\phi(v))\). If \(\phi(v)=1\), the same factor
annihilates \(v\ne0\). Since \(D(1/\lambda)=1-\phi(v)\), we obtain
\begin{equation}
 \lambda\in\sigma(T+F)\ \Longleftrightarrow\
 D(1/\lambda)=0\ \Longleftrightarrow\
 \lambda\text{ is an eigenvalue of }T+F\qquad(\lambda\ne0).    \label{eq:dictionary}
\end{equation}
In the invariant-subspace example on the first page all the coefficients
\(\phi(T^n u)\) vanish. There \(D\equiv1\), which proves the observation
made there, including its assertion about scalar multiples.

\newpage
\section{Slow growth forces infinitely many zeros}
For the global growth bound in Theorem~\ref{thm:main}, the conclusion
we need is the finite-zero case of Hadamard's factorization theorem
\cite{Hadamard,Stein}. We give an elementary proof that needs the
growth estimate only on a sequence of circles.

\begin{lemma}\label{lem:zeros}
Let \(D\) be entire with \(D(0)=1\). If
\(\log \max_{|z|=r}|D(z)|=o(r)\) along a sequence \(r\to\infty\),
then \(D\) is a polynomial or has infinitely many distinct zeros.
\end{lemma}
\begin{proof}
Suppose \(D\) has finitely many zeros. Form a polynomial \(P\) from these
zeros, counted with their finite multiplicities, taking \(P=1\) if there
are none. The entire function \(D/P\) never vanishes, so it has an entire
logarithm \(H\). Set \(A_r=\max_{|z|=r}\operatorname{Re}H(z)\). Since
\(\min_{|z|=r}|P(z)|\) is bounded below away from zero for large \(r\),
\(A_r\le \log\max_{|z|=r}|D(z)|+O(1)\).
Write \(H(z)=\sum_{j\ge0}h_jz^j\). For \(j\ge1\) the \(j\)-th Fourier
coefficient of \(\operatorname{Re}H(re^{it})\) is \(h_jr^j/2\).
The absolute value of any Fourier coefficient of
\(A_r-\operatorname{Re}H(re^{it})\) is at most its mean, since this
function is nonnegative. Consequently
\[
                |h_j|r^j\le 2\big(A_r-\operatorname{Re}H(0)\big).
\]
Along the given radii the right-hand side is \(o(r)\). Thus \(h_j=0\)
for every \(j\ge1\), and \(D=e^{h_0}P\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose \(T\) from Lemma~\ref{lem:power} with
\(\delta_n=\min\{\varepsilon_n,1/(2n)!\}\). The power bound implies
quasinilpotence. Fix \(F=u\otimes\phi\ne0\). We verify the two hypotheses
that force zeros in \eqref{eq:d}.

\emph{Cyclicity prevents the series from terminating.}
The kernel of \(T\) is invariant. Hence \(T\) is injective: otherwise
either its kernel is a nonzero proper invariant subspace or \(T=0\),
which also has such subspaces. If the coefficients in \eqref{eq:d}
vanished for every \(n\ge N\), the nonzero vector \(T^Nu\) and all its
iterates would lie in \(\ker\phi\). This contradicts cyclicity of \(T^Nu\).
Thus \(D\) is not a polynomial. This uses exactly the orbit argument in
Tcaciuc's proof of Theorem~2.3 \cite{Tcaciuc}.

\emph{The power bound prevents exponential growth.}
Writing \(K=\|\phi\|\,\|u\|\), for \(r\ge1\) we have
\[
 \max_{|z|=r}|D(z)|\le 1+Kr\sum_{n\ge0}\frac{r^n}{(2n)!}
          =1+Kr\cosh\sqrt r\ \le\ 1+Kr e^{\sqrt r}.
\]
The logarithm of the last expression is \(o(r)\). Lemma~\ref{lem:zeros}
forces infinitely many distinct zeros of \(D\). All are nonzero since
\(D(0)=1\); they have no finite accumulation point because \(D\) is
entire and nonzero. By \eqref{eq:dictionary} their reciprocals are
precisely the nonzero spectral points of \(T+F\), and all are eigenvalues.
Their only accumulation point is \(0\).
\end{proof}

\newpage
\section{Consequences and scope}
\paragraph{Rank two suffices.}
For the \(T\) of Theorem~\ref{thm:main}, the least positive rank of a
perturbation preserving quasinilpotence is exactly two. The upper bound
is Tcaciuc's similarity argument \cite[Section~4]{Tcaciuc}.
Choose \(0\ne N=u\otimes\psi\) with \(\psi(u)=0\), so \(N^2=0\).
For \(t\ne0\), \(I+tN\) is invertible with inverse \(I-tN\).
The conjugate \(S_t=(I-tN)T(I+tN)\) is quasinilpotent, and
\[
        S_t-T=t(TN-NT)-t^2NTN
\]
has range in \(\spn\{u,Tu\}\). If \(S_t=T\), then \(N\) commutes with
\(T\), forcing the line \(\C u\) to be invariant. Thus \(S_t-T\ne0\);
Theorem~\ref{thm:main} excludes rank one. Also \(\|S_t-T\|\to0\)
as \(t\to0\).

\paragraph{Every rank-one perturbation acquires a hyperinvariant half-space.}
Here a half-space is a closed subspace of infinite dimension and infinite
codimension. Put \(A=T+F\) and split its nonzero eigenvalues into two
infinite sets. For each eigenvalue \(\lambda\) take its Riesz projection
\(P_\lambda\). These nonzero projections have pairwise zero products and
commute with every operator commuting with \(A\)
\cite[Chapter~III, Section~6]{Kato}. The closed span of the projection
ranges belonging to the first set is therefore hyperinvariant and
infinite-dimensional. The projections from the second set annihilate that
span, while each fixes its own range. Choosing one nonzero vector from
each of the latter ranges gives infinitely many independent cosets, as
required. Tcaciuc proved that if a quasinilpotent operator on a separable
Banach space and its adjoint both have empty point spectrum, then in each
rank-one direction at most two nonzero multiples can fail to give an
invariant half-space \cite[Theorem~3.3]{Tcaciuc}.

\paragraph{What this says about Tcaciuc's second question.}
Question~2 asks if the existence of \emph{one} rank-one \(F\) with both
\(T\) and \(T+F\) quasinilpotent forces \(T\) to have an invariant
subspace \cite[Section~4]{Tcaciuc}. The argument yields the following
special case. Suppose \(T\) is quasinilpotent and
\[
   \liminf_{r\to\infty}\frac1r
      \log\max_{|z|=r}\|(I-zT)^{-1}\|=0.
\]
For such an \(F=u\otimes\phi\), \eqref{eq:dictionary} says that \(D\)
has no zeros. Its growth satisfies Lemma~\ref{lem:zeros} along a sequence
of radii. Hence \(D\) is a zero-free polynomial with \(D(0)=1\), so
\(D\equiv1\). By \eqref{eq:d}, the entire orbit of \(u\) belongs to the
proper subspace \(\ker\phi\). Its closed span is the required nonzero
invariant subspace. The unrestricted implication of Question~2 is beyond
this argument.

\smallskip
\noindent\emph{About this draft.} This is an AI-generated proposed proof
shared through \href{https://proofsandpeople.org/}{Proofs and People}
for independent checking and development. The reference for the
underlying operator is Sirotkin's paper. In checking the deduction, the
point to verify there is the order of parameter choices in
\eqref{eq:later}--\eqref{eq:head} against the power estimate on p.~166.

\end{document}